\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Monodromy of rational curves on K3 surfaces of genera five and six},pdfsubject={Algebraic geometry and enumerative monodromy}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbf C}\newcommand{\ZZ}{\mathbf Z}\newcommand{\QQ}{\mathbf Q}
\newcommand{\OO}{\mathcal O}\newcommand{\cF}{\mathcal F}\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\DeclareMathOperator{\Gr}{Gr}\DeclareMathOperator{\Bl}{Bl}\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Sing}{Sing}\DeclareMathOperator{\Aut}{Aut}

\newcommand{\bPGL}{\mathrm{PGL}}
\title[Monodromy of rational curves on K3 surfaces]{Monodromy of rational curves on K3 surfaces\\ of genera five and six}
\author{Aarush Sheth}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We prove that the geometric monodromy groups of primitive rational hyperplane sections of complex K3 surfaces in genera five and six are $\mathfrak S_{176\,256}$ and $\mathfrak S_{1\,073\,720}$. For a general del Pezzo surface $Y$ of degree four or five and a general anticanonical curve $E$, we study the restriction of rational curves in $|-2K_Y|$ to $E$. The inertia groups away from the discriminant of the elliptic linear system generate a transitive subgroup. Applying this to two del Pezzo surfaces meeting along $E$ gives double transitivity for the K3 sections. At a general point of the cuspidal divisor, two sections coalesce and all the others are unramified.
\end{abstract}
\maketitle
\markboth{Monodromy of rational curves on K3 surfaces}{Genera five and six}

\section{Introduction}\label{sec:intro}

Let $L$ be a primitive polarization of degree $2g-2$ on a complex K3 surface $S$. For general $(S,L)$, Chen's theorem says that every rational curve in $|L|$ has $g$ ordinary nodes \cite{Chen}. Beauville's calculation with compactified Jacobians then gives the Yau--Zaslow count \cite{Beauville,YZ}
\[
                      N_g=[q^g]\prod_{k\ge1}(1-q^k)^{-24}.
\]
Let $U_g$ be a dense open in the moduli space of primitively polarized complex K3 surfaces over which the rational curves form a finite étale cover $\cR_g\to U_g$. We consider the image $M_g$ of $\pi_1(U_g)$ in the symmetric group of a fiber of this cover. In the genera considered here we may take $U_g$ in the open of surfaces with trivial polarized automorphism group. The group is independent of further shrinking, since the inclusion of a dense open in a smooth complex variety induces a surjection on fundamental groups.

\begin{theorem}\label{th:main}
In genera five and six the monodromy groups are
\[
                    M_5=\mathfrak S_{176\,256},\qquad
                    M_6=\mathfrak S_{1\,073\,720}.
\]
\end{theorem}

In genus two the rational sections are the inverse images of the bitangents of the branch sextic, so full monodromy follows from Harris's theorem on bitangents \cite{Harris}. Zhan proved full symmetry through genus three \cite{Zhan}, and Saini obtained it in genera three and four \cite{Saini}. In genera five and six transitivity follows from the irreducibility of the universal Severi variety proved by Ciliberto and Dedieu \cite[Theorems 2.1 and 2.2]{CD}. To obtain the symmetric group we use Harris's method \cite{Harris}. We prove that the cover of ordered pairs of distinct rational sections is irreducible, and find a divisor over which exactly two sections come together. Double transitivity then gives a loop interchanging any two prescribed sections and fixing all the others.

Both genera admit a model $S\in|2H|$ on a threefold $V$ with $-K_V=2H$. In genus five one obtains $V$ by choosing a pencil in the net of quadrics defining $S$. In genus six it is the quintic del Pezzo threefold. Two general hyperplanes cut out del Pezzo surfaces $Y_1,Y_2$ on $V$, with common anticanonical elliptic curve $E$. A pair $C_i\in|-2K_{Y_i}|$ is induced by a single quadric section of $V$ if and only if $C_1|_E=C_2|_E$, provided neither curve contains $E$. The incidence of pairs thus involves two finite covers of the same linear system on $E$.

\begin{theorem}\label{th:restriction}
Let $Y$ be a general del Pezzo surface of degree $h=4$ or $5$ over $\CC$, and let $E\in|-K_Y|$ be general. Write $X_Y$ for the normalization of the closure in $|-2K_Y|$ of the integral rational nodal curves. Restriction gives a finite surjection
\[
              \rho_Y:X_Y\longrightarrow \Lambda_E=|\OO_E(-2K_Y)|
\]
of degree $16\,608$ if $h=4$ and $79\,416$ if $h=5$. Let $\Delta_E\subset\Lambda_E$ be the discriminant of nonreduced divisors. The normal subgroup generated by the divisorial inertia groups away from $\Delta_E$ acts transitively on a general fiber of $\rho_Y$.
\end{theorem}

The restriction maps for $Y_1$ and $Y_2$ both ramify over $\Delta_E$. Their other branch divisors come from cuspidal curves. If one of these divisors were common to the two maps for a general pair of hyperplanes, there would be a divisor of K3 surfaces with two distinct cuspidal rational sections. We rule this out by computing the tangent hyperplane to the locus of surfaces with one cusp. Theorem~\ref{th:restriction} then gives irreducibility over a general pair of hyperplanes. The dimension estimates for special pairs are given in Section~\ref{sec:pairs}.

\section{The two families of K3 surfaces}\label{sec:models}

Put $h=g-1$ and $n=2h$. In genus five the general surface in its primitive embedding is the complete intersection of three quadrics in $\PP^5$. Let $V$ be the intersection of two independent quadrics in their span. We work over the open of $\Gr(2,21)$ where $V$ is smooth and write $B$ for the family of smooth $S\in|2H|$ on these threefolds, where $H=\OO_V(1)$. Thus
\[
                     \dim B=38+(21-2-1)=56.
\]
The map to the space of nets forgets the pencil. Over a net with smooth base surface its fiber is a nonempty open in $\Gr(2,3)$. Indeed two general members intersect transversely off the base surface by Bertini, and their conormals are independent along it.

In genus six fix a smooth linear section $V=\Gr(2,5)\cap\PP^6$ of the Plücker Grassmannian. The general primitively polarized surface occurs on $V$ as a divisor of class $2H$ \cite{Mukai,BKM}. The five Plücker quadrics generate the ideal of $V$. Here $B$ is open in $|2H|=\PP^{22}$. Two general quadric sections of $V$ are isomorphic as polarized surfaces if and only if an automorphism of $V$ carries one to the other, and $\Aut(V)\simeq\bPGL_2$ \cite[(4.2)]{CDindex}.

In either family $H^3=h$ and $-K_V=2H$. The polarization on $S$ is primitive, since its divisibility in integral cohomology is locally constant and the general member is primitive. If $Y$ is a smooth hyperplane section of $V$, then $-K_Y=H|_Y$. A quadric section $C$ of $Y$ has anticanonical degree $n$ and arithmetic genus $g$. Adjunction gives $\omega_C=\OO_C(1)$, and $H^1(S,\OO_S)=0$ shows that the linear forms on its hyperplane give the complete canonical system.

The pullback of $\cR_g$ to $B$ is irreducible. In genus five the projective frames of the complete linear system form a torsor under $\bPGL_6$ over the open with trivial stabilizers. Adding the pencil has geometrically integral generic fiber as above. In genus six the generic fiber of $B\to\cF_g$, with $\cF_g$ the polarized moduli space, is geometrically integral by the description using $\Aut(V)$. In both cases the function field extension is regular. It is therefore linearly disjoint from the function field of $\cR_g$ over that of $\cF_g$.

On any fixed smooth complex K3 surface the integral rational curves of fixed class form a finite set. Their images form a constructible family by the cycle map from the space of stable maps of genus zero in that class \cite{FP}. A positive-dimensional family of distinct integral rational curves would sweep out the surface, in contradiction with non-uniruledness. By properness of the space of stable maps, a limit of rational sections has a stable lift. If the image cycle is integral with multiplicity one, there is just one nonconstant component of the domain. A stable unmarked rational tree with one nonconstant component has no contracted components, since a contracted subtree would have an unstable leaf. The limiting map is the normalization of its image.

\section{The cuspidal divisor}\label{sec:cusp}

By a cuspidal section we mean an integral rational hyperplane section with one ordinary cusp and $g-1$ ordinary nodes. In genus six we take the ambient hyperplane section of $V$ to be smooth. Let $P$ denote the open set of ordered triples of quadrics cutting out a smooth K3 in genus five, and the smooth open in $|2H|$ in genus six.

\begin{proposition}\label{prop:cuspinc}
The incidence of pairs $(S,\Pi)\in P\times(\PP^g)^\vee$ for which $S\cap\Pi$ is cuspidal is irreducible of dimension $\dim P-1$, with the condition $V\cap\Pi$ smooth in genus six.
\end{proposition}
\begin{proof}
We begin on a fixed smooth quintic del Pezzo surface $Y$. Appendix~\ref{sec:example} gives a cuspidal curve in $|-2K_Y|$. If $f:\PP^1\to Y$ normalizes such a curve, the differential has a simple zero at the cusp. Its saturated image in $f^*T_Y$ is $\OO(3)$, so
\begin{equation}\label{eq:jet}
                  0\longrightarrow\OO(3)\longrightarrow f^*T_Y
                    \longrightarrow\OO(7)\longrightarrow0 .
\end{equation}
It follows that $H^1(f^*T_Y(-Z))=0$ for any divisor $Z$ of length at most four. The scheme of maps is smooth of dimension twelve at $f$. For a marked point $p$ the condition $df(p)=0$ imposes two independent equations by first-jet evaluation. Having an ordinary cusp at the marked point and only ordinary nodes elsewhere is open in this ramification locus near $f$. After quotienting by reparametrizations, each component of the cuspidal locus has dimension $12+1-2-3=8$.

Choose a plane model $Y=\Bl_4\PP^2$. In each component the general cusp avoids the exceptional lines, by evaluation at the marked point. At another source point tangency to one of these lines imposes two conditions before the point varies. Equality of the images of two further source points on a given line imposes three conditions before the pair varies. These evaluations are submersive even with the first jet at $p$ prescribed, by \eqref{eq:jet}. Thus the general normalization meets each exceptional line transversely in two points, and the nodes of the general curve avoid all ten lines on $Y$.

Take the four centers of the plane blowup to be the three coordinate vertices and $[1:1:1]$. Denote their inverse images on the normalization by $a,b,c,d$, respectively. These are disjoint reduced divisors of degree two. Order the points of $d$ and put them at $0,1$ in a coordinate $t$ on $\PP^1$ with the cusp at infinity. Writing $a,b,c$ also for the monic quadratics defining them, the plane sextic map has the form
\[
                      [bcQ_A:acQ_B:abQ_C],
\]
with $Q_i$ of degree at most two. Write $P_A=bc$, $P_B=ac$, $P_C=ab$. The leading coefficients of the $Q_i$ will be denoted by $u_i$ and the root sum of a monic quadratic $j$ by $s_j$. For $P_i=jk$, the coefficient of $t$ in $Q_i$ must be $(\lambda+s_j+s_k)u_i$ for the same $\lambda$ in the three coordinates. This expresses proportionality of the value and first derivative of $t^{-6}(P_iQ_i)_i$ at infinity. If $t_0,t_1$ are the common values of the three polynomials at $0,1$, their remaining coefficients satisfy
\begin{equation}\label{eq:sextics}
           (1+\lambda+s_j+s_k)u_i+
              \frac{t_0}{P_i(0)}-\frac{t_1}{P_i(1)}=0
                     \qquad(i=A,B,C).
\end{equation}
Indeed the constant coefficient of $Q_i$ is $t_0/P_i(0)$.

The base $(a,b,c,\lambda)$ has dimension seven. Where at most one coefficient $1+\lambda+s_j+s_k$ is zero, the three equations have rank three in the five homogeneous unknowns $(u_A,u_B,u_C,t_0,t_1)$. Their solutions form a projective-line bundle over an irreducible open set. Where exactly two coefficients vanish the base has dimension at most five and the rank is at least two. Where all three vanish the three root sums are equal and $\lambda$ is determined, so the base has dimension at most four and the rank is at least one. The last two strata have total dimension at most seven. After the finite choice of an ordering of $d$, the above coordinates recover the parametrization of a general curve on every component. Every component of the cuspidal locus has dimension eight. Its general member must therefore come from the same irreducible open of the projective-line bundle, proving irreducibility on $Y$.

All smooth quintic del Pezzo surfaces with their anticanonical embeddings are projectively equivalent. Isomorphisms with one fixed surface form a torsor under its finite automorphism group. Thus the family over the open of smooth hyperplane sections of $V$ has irreducible fibers and is locally a product in the étale topology. It too is irreducible. Lifting a curve equation to $V$ amounts to adding the hyperplane equation times a linear form. Consequently the full incidence is irreducible and has dimension $6+8+7=21=\dim P-1$.

For existence in genus five, blow up one of the five nodes of a general cuspidal curve on the quintic surface. The node is off the ten lines, so the blowup is a smooth quartic del Pezzo surface. The strict transform is bicanonical with four nodes and a cusp. In the anticanonical embedding this gives a complete intersection of three quadrics in $\PP^4$, since the surface is itself a projectively normal intersection of two quadrics.

For irreducibility in genus five, consider four disjoint pairs on $\PP^1$ and one further point. Identifying each pair and imposing the completed local ring $\CC+t^2\CC[[t]]$ at the last point gives all abstract curves of the required singularity type. In an affine coordinate containing the marked points, write $q_i$ for their five quadratic equations, the last a square. The differentials $dt/q_i$ form a basis of the dualizing system by Rosenlicht's residue criterion \cite{Ros}. The two residues at each node add to zero, and the residue at the double pole is zero. Independence follows from their principal parts. The canonical map has coordinates $\prod_{j\ne i}q_j$. The configurations form an irreducible family, as do the projective frames of their canonical systems. The open on which the canonical image is a complete intersection contains the curve constructed on the quartic del Pezzo. For fixed $\Pi$ this family of embedded curves has dimension $9-3+24=30$, since a source automorphism permutes a finite set of more than two marked points. Every cuspidal section of a complete intersection K3 arises this way. The independent restricted equations form a frame of the three quadrics in its ideal. Choosing the frame and the lifts to $\PP^5$ adds $9+18$ parameters, with irreducible fibers. Varying $\Pi$ adds five, giving $62=\dim P-1$.

In these dimension counts a general lift is smooth. Away from $\Pi$ the free linear coefficients give Bertini, applied successively to the three equations in genus five. Along a smooth point of the curve the tangential differentials already have full rank. At each of its finitely many singular points singular lifts form a proper hyperplane in the space of normal derivatives.
\end{proof}

Fix a cuspidal section $C=S\cap\Pi$. Its Tjurina scheme $T$ consists of the reduced nodes and the tangent double point at the cusp. In coordinates $y^2=x^3$ the local algebra at the cusp is $\CC[x]/(x^2)$. Choose a trivialization of $\OO_T(1)$, use its square for $\OO_T(2)$, and set
\[
 R=H^0(T,\OO_T),\qquad
 W=\operatorname{im}\bigl(H^0(\Pi,\OO(1))\longrightarrow R\bigr).
\]
The $g$ singular points impose independent conditions on linear forms on $\Pi$. Indeed $C$ spans $\Pi$, and a hyperplane through all these points would meet it in degree at least $2g>\deg C$. Thus $W=\ker\alpha$ for a linear functional $\alpha$ on the $(g+1)$-dimensional algebra $R$.

Multiplication followed by $\alpha$ is a perfect pairing on $R$. Its coefficient on the tangent derivative at the cusp is nonzero by independence of the reduced values. To see that the coefficient at any one node is nonzero, omit that node and retain the whole tangent double point. A form vanishing on the remaining scheme would vanish on the normalization to order at least three at the cusp and at least two in total over each of the other $g-2$ nodes. This would give degree at least $3+2(g-2)>2g-2$. The pairing is therefore nondegenerate on every reduced factor. On the cusp factor its determinant is minus the square of the derivative coefficient. In particular
\begin{equation}\label{eq:perp}
               \{b\in R:\alpha(bW)=0\}=\CC\cdot1.
\end{equation}
Quadrics on $\Pi$ restrict onto $R$. In coordinates with the singular points at the vertices the squares prescribe their reduced values. The product of the cusp coordinate with a coordinate varying in its tangent direction supplies the missing derivative.

In genus six let $z$ define $\Pi$ and $F$ define $S$ on $V$. Denote by $v\in H^0(T,\OO_T(1))$ the derivative of $F$ in the normal direction dual to $z$. Locally one lifts $\partial_z$ to a vector along $T$ after trivializing the hyperplane bundle. The derivative is independent of the lift because $d(F|_Y)$ vanishes on the Tjurina scheme, where $Y=V\cap\Pi$. Replacing $F$ by another extension of its restriction changes $v$ by a linear form on $T$, up to the scalar used for the equation. The condition $v\notin W$ thus makes sense for $(V,\Pi,C)$. It holds on a dense open of the incidence by Proposition~\ref{prop:cuspinc} and the example in Appendix~\ref{sec:example}.

\begin{proposition}\label{prop:isolated}
The closure $D$ in $P$ of the image of the incidence of Proposition~\ref{prop:cuspinc} is a divisor. Every hyperplane section of a general $S\in D$ is integral. Just one of its rational sections is cuspidal, and all the others are nodal.
\end{proposition}
\begin{proof}
The incidence is irreducible and has finite fibers over $P$ by Section~\ref{sec:models}, so its image has irreducible closure of codimension one. We compute the tangent space at a general point of $D$.

In genus six a variation $\dot F$ with fixed $\Pi$ gives $\dot F|_T$ in the product of the local versal tangent spaces. All such parameters occur since quadrics restrict onto $R$. Moving $\Pi$ adds $vW$ up to sign. Smoothness of $S$ makes $v$ a unit in the chosen trivialization. The cusp and the nodes have smooth miniversal bases, so surjectivity on tangent spaces makes the classifying map a submersion. The locus preserving these singularities is the inverse image of their origins. At a general point the tangent space of its projection to $P$ is consequently the kernel of
\begin{equation}\label{eq:con}
                   \dot F\longmapsto \alpha(v^{-1}\dot F|_T).
\end{equation}
Generic smoothness identifies this projected tangent space with $T_SD$. To determine which variations it contains, take any hyperplane with equation $z'$ and put $e=z'|_T\in W$. Annihilation of all variations $z'\ell$, with $\ell$ a linear form, gives $v^{-1}e\in\CC$ by \eqref{eq:perp}. Since $v\notin W$, this forces $e=0$. The singular vertices span $\Pi$, so $z'$ defines $\Pi$ itself.

For genus five, write the restricted equations as $Q_1,Q_2,Q_3$. At each singularity eliminate two equations with independent differentials and take the class of the remaining variation in the Tjurina algebra. It is $\sum_j\lambda_j\dot Q_j|_T$ for a tuple $\lambda\in R^3$ whose reduced value at each vertex spans the left kernel of the rank-two Jacobian there. Changing the local equation multiplies the tuple by a unit. A general constant combination of its entries is a unit on all of $T$, so quadric variations again surject onto the versal tangent space. Write $L_j$ for the normal derivative of the $j$th equation and $v=\sum_j\lambda_jL_j|_T$. It is a unit by smoothness of $S$. The conormal is now
\[
          (\dot Q_j)\longmapsto\alpha\left(v^{-1}\sum_j\lambda_j\dot Q_j|_T\right).
\]
If it vanishes on all triples divisible by $z'$, equation~\eqref{eq:perp} gives $v^{-1}e\lambda_j=c_j\in\CC$ for each $j$. If $(c_j)$ is nonzero, every reduced Jacobian has this same left kernel. The restricted quadric $\sum c_jQ_j$ would then be singular at five points spanning $\PP^4$, and hence identically zero, contrary to independence of the restricted quadrics. Thus all $c_j$ vanish. As $\lambda$ is nonzero at every vertex, $e$ vanishes at all five and $z'$ again defines $\Pi$.

Let $Z\subset P$ be the closure of the locus of surfaces admitting a nonintegral hyperplane section or an integral rational section with a singularity worse than a node. The first locus is closed by flatness of the hyperplane family and properness of the space of hyperplanes. The second is constructible by the stable-map description and openness of nodality among integral rational sections. A very general surface has Picard group generated by its polarization and satisfies Chen's theorem. Hence neither locus contains an open of $P$, and $Z$ is proper. Since $D\subset Z$ is a divisor, it is the only local component of $Z$ at a general $S\in D$.

Suppose another hyperplane $\Pi'$ gave one of the sections defining $Z$ at this $S$. Adding a multiple of its equation $z'$ times a linear form to the quadric, or to any of the three quadrics, fixes the whole section at $\Pi'$. All these variations would belong to $T_SD$. The conormal calculation forces $\Pi'=\Pi$. Since the section at $\Pi$ is integral and cuspidal, this proves the assertion. In genus five it also shows that the locus with two distinct cuspidal sections has codimension at least two after passing to the net space and after marking a pencil. The two changes of parameter are smooth with constant relative dimension on their respective opens.
\end{proof}

\begin{corollary}\label{cor:transposition}
A meridian about $D$ induces a single transposition on the rational sections.
\end{corollary}
\begin{proof}
At the general cuspidal section write $u_1,\ldots,u_{g-1}$ for the node smoothing parameters and $y^2=x^3+ax+b$ for the cusp deformation. The differential in the $g$ hyperplane directions to $(u_1,\ldots,u_{g-1},b)$ is an isomorphism. In fact it evaluates a linear form at the $g$ vertices, with a nonzero factor at each. All nearby sections are integral, and rationality requires $\delta=1$ in each of the $g$ singular neighborhoods. No singularity occurs elsewhere after shrinking, by properness. The equations are $u_i=0$ and the cusp discriminant, whose normalization is $a=-3t^2$, $b=2t^3$.

Solve the equations $u_i=0$, $b=2t^3$ for the hyperplane by the implicit function theorem. Substitution in the equation for $a$ gives $s(S)+t^2(3+O(t))=0$. The differential $ds$ is nonzero by submersivity of the full classifying map. An analytic square root of the unit thus identifies the projection with simple ramification in a transverse coordinate. Its multiplicity also agrees with the compactified-Jacobian formula of Fantechi, Göttsche and van Straten \cite{FGS}.

At each remaining rational section there are $g$ nodes. Their smoothing parameters have invertible derivative in the hyperplane directions by the same degree calculation, applied on the smooth K3 itself. Each therefore gives a single étale branch. Properness of stable maps accounts for all branches over $S$, because all limiting sections are integral by Proposition~\ref{prop:isolated} and have unique stable lifts.
\end{proof}

\section{The branch of the restriction map}\label{sec:elliptic}

Let $Y$ be a smooth del Pezzo surface of degree $h$, let $D_Y=-2K_Y$, and fix a smooth $E\in|-K_Y|$. We use $h=4,5$ and, after a blowup, $h=3$. As before $n=2h$ and $\Lambda_E=|\OO_E(D_Y)|\simeq\PP^{n-1}$.

If $f:\PP^1\to Y$ is an immersion of anticanonical degree $d_0$, its normal bundle is $N_f=\OO(d_0-2)$. For an integral nodal image $C$ and its normalization $f$, the ideal $I$ of the nodes on $C$ is the conductor. With $P_f$ the sum of their preimages, $I=f_*\OO_{\PP^1}(-P_f)$ and $f^*\omega_C(-P_f)=\omega_{\PP^1}$. Adjunction gives $I\otimes\OO_C(C)=f_*N_f$. The exact sequence for $I$ twisted by $\OO_C(C)$, together with $H^1(N_f)=0$ and $H^1(Y,\OO_Y)=0$, shows that the linear system deforms the nodes independently. The nodal locus is smooth there with tangent space $H^0(N_f)$.

\begin{proposition}\label{prop:degree}
For a general $Y$ of degree $3,4,5$ the morphism $\rho_Y:X_Y\to\Lambda_E$ is finite of degree $3\,240$, $16\,608$, $79\,416$, respectively.
\end{proposition}
\begin{proof}
The space of rational curves of class $D_Y$ is irreducible by Testa's theorem \cite{Testa}, and nonempty by the counts below. The general normalization is immersed with nodal image \cite[Lemma 2.31 and Proposition 2.32]{KLSW}. Thus $\dim X_Y=n-1$. A cycle in its closure is the image cycle of a tree of rational curves. No component of such a tree can dominate $E$. The linear projection given by restriction therefore has no base point on the Severi closure. Its pullback of $\OO(1)$ is the hyperplane bundle, still ample on the finite normalization. Consequently $\rho_Y$ is finite and surjective. The same finiteness argument works for any smooth $Y,E$ for which the locus is nonempty of dimension $n-1$.

The degree of $\rho_Y$ is the projective degree of the Severi closure. To compute it, impose passage through $n-1$ general points of $Y$. Marking $n-1$ points on curves in the boundary gives a family of dimension at most $(n-2)+(n-1)<\dim Y^{n-1}$. The same inequality holds when a marked point is required to be a node of a nodal curve. At the remaining curves the point conditions cut transversely by evaluation of $\OO(n-2)$ at $n-1$ distinct preimages. In the plane model of $Y$, the class $D_Y$ is that of sextics double at each of $9-h$ general points. The three degrees are the entries $N_{6,(2^6)},N_{6,(2^5)},N_{6,(2^4)}$ of Göttsche and Pandharipande \cite[Theorem 4.1 and \S5.2]{GP}.
\end{proof}

The discriminant $\Delta_E$ is irreducible. In fact it is the image of the projective bundle of pairs $(z,Z')$ with $z\in E$ and $Z'\in|\OO_E(D_Y)(-2z)|$ under $(z,Z')\mapsto 2z+Z'$. Its general point has exactly one point of multiplicity two.

\begin{proposition}\label{prop:branch}
Suppose $(Y,E)$ is general and $h=4$ or $5$. A ramification divisor of $\rho_Y$ with image different from $\Delta_E$ parametrizes, at its general point, curves with one ordinary cusp and only nodes elsewhere. At a general point of $\Delta_E$ the inertia permutation has $m$ disjoint two-cycles, where
\[
        m=3\,240\quad(h=4),\qquad m=16\,608\quad(h=5).
\]
All its other cycles have length one.
\end{proposition}
\begin{proof}
By finiteness, the family of image cycles of a prime divisor of $X_Y$ has dimension $n-2$. Write a general cycle in this family as $\sum m_iC_i$, with the $C_i$ distinct and $d_i=-K_Y\cdot C_i$. There are only finitely many possibilities for the component classes. Their degrees are bounded by $n$ and their squares are bounded below by adjunction and above by the Hodge index theorem. The intersection form is negative definite on $K_Y^\perp$.

For an integral family of rational curves the characteristic map at the general point injects into $H^0(N_f/\mathrm{tors})$, where $f$ is the normalization map \cite[Lemma 2.25]{KLSW}. If $df$ vanishes on a divisor of length $r$ and the anticanonical degree is $d_i$, this line bundle is $\OO(d_i-2-r)$. Each component thus varies in dimension at most $d_i-1$. For $d_i>1$ equality requires immersion, and an integral curve of degree one is a line. A sole component occurring with multiplicity at least two gives dimension at most $n/2-1$. With at least two components, one multiple, the dimension is at most $\sum(d_i-1)\le n-3$. The only reducible cycles occurring in dimension $n-2$ are therefore reduced unions $C_1+C_2$. Their components are independently general in families of dimensions $d_1-1,d_2-1$.

Both component maps are immersions. Assume $d_2\ge d_1$, so $d_2\ge4$. The tangent-normal sequence of $f_2$ gives surjectivity of evaluation of $f_2^*T_Y$ on any divisor of length at most three. For fixed $C_1$, meeting a singular point of $C_1$ or being tangent to its smooth locus imposes two conditions at one moving point of the source. A double point of $C_2$ on $C_1$ imposes three value conditions at two moving points. Hence all intersections of the general components are transverse and at smooth points. For general $E$ all their intersections with $E$ are transverse at distinct points away from their singularities and from $C_1\cap C_2$, by Bertini applied to the finitely many component families.

An unmarked stable map with cycle $C_1+C_2$ is obtained by joining the two normalizations at one of their intersections. Indeed a tree with only two nonconstant vertices cannot contain a stable contracted vertex. There are finitely many such lifts. For one lift, let $p_i$ be the preimage of the attaching point on the $i$th component. The normal sheaf $N$ of the map is invertible and restricts to $N_{f_i}(p_i)=\OO(d_i-1)$. Locally the map at the join is the inclusion $xy=0$ in a smooth surface. A smoothing $xy=\epsilon$ allows a simple pole in the normal of each branch with the same coefficient. The two principal parts give the indicated twists and identify their fibers at the join \cite{BHT}. The normalization sequence gives $H^1(N)=0$, since the component bundles are generated at $p_i$. Global sections of $N$ generate its fiber at the join, so unobstructedness gives a smoothing of every lift. A general smoothing is birational. Otherwise its image cycle would be a multiple, and by properness of the Chow variety the same multiplicity would divide $C_1+C_2$. The differential of restriction has kernel $H^0(N(-f^*E))$ because the points on $E$ are distinct transverse intersections. Both component degrees after twisting are $-1$, so this kernel is zero. Since $h^0(N)=d_1+d_2-1=n-1$, the map to $\Lambda_E$ is étale at each lift. The proper birational cycle map is finite near this finite fiber. Its source is smooth at each lift, so these germs give the branches of the normalization $X_Y$ above $C_1+C_2$.

For an integral immersed curve with singularities disjoint from $E$ the stable lift is unique. The kernel of restriction is again $H^0(N_f(-f^*E))$, which is $H^0(\OO(-2))=0$. This formula includes tangency of any order at a smooth point. In coordinates $E=(y=0)$ a branch $y=\phi(x)$ with contact order $e$ has fixed intersection with $E$ exactly when its first-order variation vanishes modulo $x^e$. An immersed curve singular on $E$ has image in $\Delta_E$. We are left, off $\Delta_E$, with integral nonimmersed curves. The characteristic-map bound in dimension $n-2$ forces $r=1$. The saturated tangent and its quotient in $f^*T_Y$ have degrees $3$ and $n-3$, so the general map is free. The codimension-one singularity classification of Kass, Levine, Solomon and Wickelgren applies in characteristic zero for $K_Y^2\ge4$ \cite[Proposition 2.40]{KLSW}. It gives an ordinary cusp and ordinary nodes elsewhere.

Take $Z=2z+z_3+\cdots+z_n$ general in $\Delta_E$. All its preimages are integral nodal curves. Indeed the reducible boundary has dimension at most $n-2$, as does the integral nonnodal locus by generic nodality. In each family of dimension $n-2$ a nonreduced intersection imposes at least one condition as $E$ varies, since a general anticanonical member meets each fixed reduced curve transversely at smooth points. The nonreduced cycles themselves have smaller dimension by the preceding bounds. Thus for general $E$ the exceptional families have dimension at most $n-3$ above $\Delta_E$.

An image curve smooth at $z$ is unramified by the normal-bundle calculation. If it has a node at $z$, both branches are transverse to $E$, and its strict transform on $Y'=\Bl_zY$ has class $-2K_{Y'}$. The transform $E'$ of $E$ is anticanonical. For fixed $z$ the residual divisor $Z-2z$ ranges over $|\OO_{E'}(-2K_{Y'})|$. Since $Y,E,z$ are general, $Y'$ is a general smooth del Pezzo of degree $h-1$. Proposition~\ref{prop:degree} gives $m$ distinct curves over the general residual divisor. The restriction map with this $E'$ fixed is generically étale in characteristic zero. The general curves are nodal and meet the exceptional line at two different smooth points transversely. The last assertion follows by first-jet and two-point evaluation on the general immersed normalization, of anticanonical degree $n-2\ge6$, since tangency costs two conditions at one variable point, and a node on the line costs three at two variable points. Taking $Z-2z$ disjoint from $E'\cap E_z$, where $E_z$ is the exceptional line, gives a bijection by blowdown with the curves having a node at $z$.

Fix the other $n-2$ points on one of these curves. Their conditions on $H^0(\OO(n-2))$ are independent, and the remaining tangent line is spanned by a section nonzero at both preimages of $z$. Thus the two intersections near $z$ have nonzero velocities on $E$. In an additive local parameter their sum is fixed by linear equivalence, so the velocities are opposite. With the residual points fixed, a local parameter of the unordered system at $Z$ is the square of the difference of these two coordinates. It vanishes to order two on the source. The residual points are local coordinates on $\Delta_E$, since multiplication by two on $E$ is étale. Each of the $m$ curves with a node at $z$ therefore contributes a two-cycle.
\end{proof}

\section{Inertia away from the discriminant}\label{sec:group}

Let $G$ be the monodromy group of $\rho_Y$ and $K$ the normal subgroup in Theorem~\ref{th:restriction}. The monodromy on the $n$ points of $C|_E$, as $C$ varies on $X_Y$, enters through the following incidence.

\begin{lemma}\label{lem:marked}
Over the open of $X_Y$ where $C$ is nodal and $C|_E$ is reduced with support in $C_{\rm sm}$, the cover marking one point $z\in C\cap E$ is irreducible.
\end{lemma}
\begin{proof}
Each component of this finite étale cover dominates the open in $X_Y$. It also dominates $E$, since a constant marked point would place the image of $\rho_Y$ in the hyperplane of divisors through that point. Fix a general $z\in E$ and write $\pi:Y'\to Y$ for its blowup. Strict transform identifies the fiber over $z$ with an open in the rational locus of class $\pi^*(-2K_Y)-E_z$ on $Y'$. In fact every curve in the fiber is smooth at $z$, and the inverse operation contracts $E_z$ on the locus meeting it transversely once and satisfying the given nodality and intersection conditions. Both operations apply in families. The blowup is a del Pezzo surface of degree at least three. By Testa's theorem the nonempty open in question is irreducible \cite{Testa}. Distinct components of the marked cover would be disjoint, since it is étale over a smooth base, and both would meet this general fiber.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:restriction}]
Fix a sheet $x$ with stabilizer $G_x$. The number of $K$-orbits is $b=[G:KG_x]$, a divisor of $d=\deg\rho_Y$. Write $L$ for the fixed field of $KG_x$ in the Galois closure. Thus $L\subset\CC(X_Y)$ and $L$ lies in the Galois subextension with group $G/K$. This last extension is unramified in codimension one outside $\Delta_E$, with inertia of order at most two along $\Delta_E$ by Proposition~\ref{prop:branch}.

Choose an origin on $E$ such that the divisors in $\Lambda_E$ have sum zero. This is possible since multiplication by $n$ is surjective. The cover ordering the $n$ points is
\[
         A_E=\ker(E^n\xrightarrow{+}E)\longrightarrow
                 A_E/\mathfrak S_n=\Lambda_E .
\]
The variety $A_E$ is isomorphic to $E^{n-1}$, and its generic inertia above $\Delta_E$ has order two. Normalize $A_E$ in the compositum of $\CC(A_E)$ and the extension with group $G/K$. By Abhyankar's lemma the resulting cover $\widehat A\to A_E$ is unramified in codimension one, and purity gives étaleness everywhere \cite{Stacks}. With an origin chosen above the origin it is an isogeny. Its deck group $A$ is an abelian quotient of the lattice
\[
       \pi_1(A_E)=M\oplus M,\qquad M=\ker(\ZZ^n\xrightarrow{+}\ZZ).
\]
Both fields in the compositum are Galois over $\CC(\Lambda_E)$. Every coordinate permutation therefore lifts to $\widehat A$, and it has a unique lift fixing the chosen origin because $A$ acts simply transitively on that fiber. These lifts give a splitting of the Galois group $Q=A\rtimes\mathfrak S_n$. The action on $A$ is induced by permutation of the coordinates on $M$.

Let $J=\operatorname{Gal}(\CC(\widehat A)/L)$ and let $J_0$ be its image in $\mathfrak S_n$. Then
\begin{equation}\label{eq:block}
          b=[\mathfrak S_n:J_0]\,\bigl|A/(A\cap J)\bigr|.
\end{equation}
Lemma~\ref{lem:marked} says that the action on the $n$ contact points over $\CC(X_Y)$ is transitive. This action is a subgroup of the action over $L$, whose image is $J_0$. In particular $J_0$ is transitive.

The index $[\mathfrak S_n:J_0]$ divides $\gcd(d,n!)$. For $n=8$ we have $d=2^5\cdot3\cdot173$ and this gcd is $96$. For $n=10$ the corresponding values are $2^3\cdot3^2\cdot1103$ and $72$. If $J_0$ preserved a nontrivial partition into blocks of size $k$, its index would be divisible by $n!/((k!)^{n/k}(n/k)!)$. The partition stabilizers have indices $105,35$ in degree eight and $945,126$ in degree ten. None divides the appropriate gcd. Thus $J_0$ is primitive. Its order is divisible by $5$ or $7$, respectively. An element of the indicated prime order is a single cycle with three fixed points, so Jordan's theorem gives $\mathfrak A_n\subset J_0$ \cite[Theorem 1.1]{Jones}.

The group $A'=A/(A\cap J)$ is an $\mathfrak A_n$-equivariant quotient of $M\oplus M$ of order dividing $d$. Indeed $A\cap J$ is stable under $J$ and conjugation by $A$ is trivial. For a prime $p\mid d$ identify $M/pM$ with the sum-zero subspace of $\mathbf F_p^n$. Suppose an invariant subspace contains a vector with unequal coordinates. Subtract a three-cycle translate involving two such positions to obtain a nonzero vector supported on at most three positions. A double transposition can move one nonzero coordinate to an unused position and interchange two more coordinates outside the support. Subtracting its translate now gives a nonzero multiple of $e_i-e_j$. Its conjugates span $M/pM$. Every proper invariant subspace therefore consists of constant vectors. It has dimension zero for $p\nmid n$ and at most one otherwise.

A nonzero quotient of $(M/pM)^{\oplus2}$ contains the nonzero image of one summand, so has dimension at least $n-1$ for $p\nmid n$ and $n-2$ for $p\mid n$. Each bound exceeds $v_p(d)$ for the primes in the displayed factorizations. Applying it to $A'/pA'$ proves $A'=0$. Equation~\eqref{eq:block} gives $b=1$ or $2$. If $b=2$, the associated connected double cover of projective space must ramify along $\Delta_E$, by purity and simple connectedness. The meridian there would interchange the two orbits and fix no sheet. Proposition~\ref{prop:branch} gives $d-2m=10\,128$ or $46\,200$ fixed sheets. Hence $b=1$.
\end{proof}

\section{The incidence of two rational sections}\label{sec:pairs}

Let $\cA$ denote the space of triples $(V,\Pi_1,\Pi_2)$ with $\Pi_1,\Pi_2$ distinct ordered hyperplanes, where $V$ varies in the family of Section~\ref{sec:models} in genus five and is fixed in genus six. Put $Y_i=V\cap\Pi_i$ and $E=Y_1\cap Y_2$. Then $\dim\cA=48$ in genus five and $12$ in genus six. In both cases
\begin{equation}\label{eq:dimensions}
                               \dim B=\dim\cA+n .
\end{equation}
The threefold $V$ and its hyperplane sections are arithmetically Cohen--Macaulay. This follows from the complete-intersection resolution in degree four and the Pfaffian resolution in degree five. Each $Y_i$ is integral since $\Pic(V)=\ZZ H$ and $H$ is ample. Write $z_i$ for an equation of $\Pi_i$. The restriction sequence for the divisor $Y_1+Y_2$ and $H^1(V,\OO_V)=0$ give
\begin{equation}\label{eq:pencil}
0\longrightarrow \CC z_1z_2\longrightarrow H^0(V,2H)
 \longrightarrow H^0(Y_1,2H)\mathop{\times}_{H^0(E,2H)}H^0(Y_2,2H)
 \longrightarrow0 .
\end{equation}
For smooth $Y_i$ an integral curve of degree $n$ shares no component with $E$, which has degree $h$. The anticanonical sequence on $Y_i$ gives $H^0(E,\OO_E)=\CC$, even when $E$ is nonreduced. Thus two such curves with equal intersection divisors on $E$ have equations whose restrictions agree after rescaling. Their lifts to $|2H|$ on $V$ form an affine line with direction $z_1z_2$.

We may restrict the K3 base so that \emph{all} its rational sections lie on smooth $Y_i$. To see this, choose a general $V$, a general hyperplane $\Pi$, a nodal rational bicanonical curve on $Y=V\cap\Pi$, and a general lift of its equation to $V$. Smoothness of the surface $S$ follows by Bertini and by avoiding the finitely many vanishing transverse derivatives at nodes. At fixed $V$ the hyperplane, curve, and lift contribute $g$, $n-1$, and $h^0(V,H)=g+1$ parameters respectively. Nonemptiness of the curve family follows from Proposition~\ref{prop:degree}. In genus five this applies to general $Y$, since any quartic del Pezzo in $\PP^4$ extends to an intersection of two quadrics in $\PP^5$ by general choices of their linear coefficients. The incidence just constructed has dimension $\dim B$ and is quasi-finite over $B$. It therefore meets the single-curve cover over the finite étale open. This cover is irreducible by Section~\ref{sec:models}. Its closed subset with singular $Y$ has smaller dimension, and we remove its image under the finite map. On a nonnormal quintic hyperplane section the rational locus can have dimension at least eleven (Appendix~\ref{sec:nonnormal}).

\begin{proposition}\label{prop:joint}
For a general point of $\cA$, the maps $\rho_{Y_1},\rho_{Y_2}$ have no common branch divisor outside $\Delta_E$. Their fiber product over $\Lambda_E$ has exactly one irreducible component of dimension $n-1$.
\end{proposition}
\begin{proof}
Here $E$ is smooth and general in the anticanonical system of either $Y_i$, since the other hyperplane varies freely. The surfaces are general of their respective degrees by the extension of quartic del Pezzo surfaces above and the uniqueness of the smooth quintic del Pezzo.

Suppose there were another common branch divisor for a general triple $(V,\Pi_1,\Pi_2)$. By Proposition~\ref{prop:branch} the incidence of pairs of cuspidal curves having the same reduced intersection with $E$ would have dimension at least $n-2$ at a general triple. This incidence is of finite type, so it has a component of dimension at least $\dim\cA+n-2$ dominating $\cA$. Lift the two equations as in \eqref{eq:pencil}. Away from $C_1\cup C_2$ the general member of the pencil is smooth by Bertini. At a point of their common divisor on $E$ the derivative along $E$ is nonzero. At a singular point of $C_i$ off $E$, the derivative normal to $Y_i$ has nonzero slope as a function of the pencil parameter, since $z_{3-i}$ is a unit there. At all other points of $C_i$ a tangential derivative is nonzero. We obtain a family of smooth K3 surfaces with two marked cuspidal sections of dimension at least $\dim\cA+n-1=\dim B-1$. Forgetting the two marks has finite fibers. This contradicts Proposition~\ref{prop:isolated}, including its codimension assertion on the marked-pencil base in genus five.

Let $G_i$ be the monodromy groups of the two covers and $K_i$ their subgroups from Theorem~\ref{th:restriction}. Over the common étale open the joint group $G\subset G_1\times G_2$ surjects onto either factor, since further open restriction preserves monodromy. A meridian at a branch divisor of the first cover different from $\Delta_E$ has trivial second coordinate. Conjugation by $G$ gives all conjugates of its first coordinate in $G_1$. Therefore $G$ contains $K_1\times\{1\}$, and by symmetry it contains $\{1\}\times K_2$. The product of these subgroups is transitive on the pairs of sheets, giving one component over the generic point of $\Lambda_E$. Finiteness excludes any other component of dimension $n-1$. The same conclusion holds on passing to nodal curves, since the general members are nodal and the Severi closure is smooth along its nodal locus.
\end{proof}

For fixed smooth $Y_i$ let $I_E$ be the locus of pairs of integral rational nodal bicanonical curves with $C_1|_E=C_2|_E$.

\begin{lemma}\label{lem:special}
If $E$ is reduced then $\dim I_E\le n-1$. Nonreduced $E$ occur only in degree five, in codimension at least five in $\cA$ on the smooth-$Y_i$ open. For these triples $\dim I_E\le n$.
\end{lemma}
\begin{proof}
When $E$ is smooth, the finite projection argument of Proposition~\ref{prop:degree} applies at fixed $Y_i,E$. Now suppose $E$ is reduced and singular. Fix an intersection divisor $Z$ on $E$ and take a general member $C$ of any reduced irreducible family in the fiber on one side. Modulo the equation of $C$, a tangent vector preserving $Z$ has the form $s_E G$, where $s_E$ defines $E$ and $G\in H^0(Y_i,-K_{Y_i})$. A node off $E$ imposes $G=0$ there. A node lying on $E_{\rm sm}$ at the general member stays fixed in $\operatorname{Supp}Z$, as one sees after marking the nodes étale locally. Differentiation of the gradient of the curve equation at this fixed point gives $G\,ds_E=0$, hence $G=0$ there as well. The $g$ nodes impose independent conditions on linear forms on $Y_i$ by the degree argument of Section~\ref{sec:cusp}. A family in the fiber with $r$ nodes on $\Sing E$ consequently has dimension at most $r$.

Since $\Sing E$ is finite, the family of curves with $r$ nodes there has dimension at most $n-1-2r$. At a fixed transverse node the two branch-normal velocities must vanish if its location is fixed. On $N_f=\OO(n-2)$ the resulting evaluations at $2r$ distinct points are independent, because $4r\le C\cdot E=n$ by the local intersection inequality for two singular plane curves. Stratify $I_E$ by the numbers $r_i$ of such nodes, and suppose $r_1\le r_2$. Projection to $C_2$ has image of dimension at most $n-1-2r_2$ and fibers of dimension at most $r_1$. This gives $\dim I_E\le n-1$.

A multiple component of $E$ has degree at most two. In degree four a double conic would make $-K_{Y_i}$ divisible by two, which its plane blowup class excludes. Subtracting a double line $2L$ leaves an effective class of degree two and square $-4$. A conic has square zero, two distinct lines have square at least $-2$ in sum, and a second doubled line would again make $-K_{Y_i}$ divisible by two.

For degree five use the plane basis $l,e_1,\ldots,e_4$. The irreducible conics have classes $l-e_i$ and $2l-\sum e_i$. Indeed $al-\sum m_i e_i$ satisfies $3a-\sum m_i=2$ and $a^2=\sum m_i^2$, whence $a\le2$ by Cauchy--Schwarz, giving the stated list. Twice the last class leaves negative plane degree. After subtracting $2(l-e_i)$ the residual $l+e_i-\sum_{j\ne i}e_j$ is ineffective because the other three centers are noncollinear. In the remaining case we may use a blowdown in which the double line is $e_1$. Each of the ten lines can be made exceptional by a quadratic transformation. The residual class is $3l-3e_1-e_2-e_3-e_4$. Its plane cubic is a union of lines through the first point and must contain the join to each of the other three. These strict transforms exhaust the class. Thus there are ten nonreduced anticanonical divisors. At fixed $V,\Pi_1$ they impose codimension five on $\Pi_2$, which restricts to the full $|-K_{Y_1}|\simeq\PP^5$ with constant-dimensional fibers.

The three residual lines are disjoint on $Y_1$. Away from the double line $L$, the scheme $E$ is therefore smooth. There can be at most one node of $C_i$ on $L$, since $C_i\cdot L=2$. The tangent calculation at all other nodes gives fiber dimension at most one with $Z$ fixed. Projecting to either curve gives $\dim I_E\le(n-1)+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Restrict $B$ as above. Each component of the étale cover of ordered distinct sections has dimension $\dim B$. Suppose its image in $\cA$ has codimension $k$. The general fiber of this projection has dimension $n+k$ by \eqref{eq:dimensions}. Since the lifts of a fixed pair $(C_1,C_2)$ form an affine line, $\dim I_E\ge n-1+k$ at the generic ambient triple of this image. If $E$ is reduced, Lemma~\ref{lem:special} gives $k=0$. If $E$ is nonreduced, it gives both $k\ge5$ and $n-1+k\le n$, an impossibility.

Every component thus dominates $\cA$. At a general triple the affine lines of lifts form a torsor under a line bundle over $I_E$, by \eqref{eq:pencil} after local choices of the common equation on $E$. Proposition~\ref{prop:joint} gives just one component of dimension $n-1$ in $I_E$, hence just one of dimension $n$ in this family of lifts. The ordered-pair cover is open in that family over the triple. Distinct components of the ordered-pair cover are disjoint, since it is étale over the smooth base $B$. If two dominated $\cA$, their general fibers would give disjoint open subsets of this one $n$-dimensional component. The ordered-pair cover is therefore irreducible, and monodromy on the rational sections is doubly transitive. By Corollary~\ref{cor:transposition} the group over moduli also contains a transposition, and so contains them all.
\end{proof}

\appendix
\section{A cuspidal section of the quintic del Pezzo surface}\label{sec:example}

We construct the curve over $\QQ$. Write $x=(x_0,\ldots,x_5)^t$ and let $A(x)$ be the alternating matrix of size five whose upper triangular entries, in the order $01,02,03,04,12,13,14,23,24,34$, are $Px$, where
\begin{equation}\label{eq:matrix}
P=\begin{pmatrix}
-8&0&0&0&0&7\\
-1&0&0&0&6&0\\
-1&0&-7&0&0&2\\
3&0&14&0&-13&0\\
12&-2&0&-7&0&0\\
-12&6&0&0&0&3\\
12&-12&0&0&0&0\\
-3&0&0&0&0&0\\
6&3&0&0&3&0\\
-3&-9&0&0&0&0
\end{pmatrix}.
\end{equation}
For any alternating matrix $M$ of this size, write $p_i(M)$ for the Pfaffian obtained by deleting row and column $i$, without a sign, and put $p(M)=(p_0(M),\ldots,p_4(M))^t$. Consider
\begin{equation}\label{eq:F}
   Y=\{p(A(x))=0\},\qquad
   F=2x_0x_1+4x_0x_4-2x_0x_5-2x_1x_4-x_1x_5-x_4x_5.
\end{equation}

\begin{lemma}\label{lem:witness}
The surface $Y$ is a smooth quintic del Pezzo. Its quadric section $F=0$ is an integral rational curve with five nodes and one ordinary cusp.
\end{lemma}
\begin{proof}
Denote the column space of $P$ by $U\subset\bigwedge^2 W_0$, where $W_0$ has dimension five. Transversality of $\PP(U)$ to $\Gr(2,W_0)$ can be checked on $\PP(U^\perp)$ in the dual Plücker space. Indeed, at a bivector with plane $L$ the affine tangent to the decomposable cone is $L\wedge W_0$. A nonzero element $\eta$ of its annihilator is a skew form with $L\subset\ker\eta$, hence of rank two. The annihilator of the affine tangent to the dual decomposable cone at $\eta$ is $\bigwedge^2\ker\eta$. All its nonzero elements are decomposable because $\dim\ker\eta=3$. Failure of transversality on either side is therefore equivalent to the existence of a rank-two $\eta\in U^\perp$ with $U\cap\bigwedge^2\ker\eta\ne0$.

Over $\mathbf F_5$ the solutions of $P^t\eta=0$ are the vectors
\[
 (u,\ u-v+2s,\ -u+v,\ 2u-2v,\ 0,\ v,\ w,\ u+2w+s,\ s,\ -v+2w+2s).
\]
Indeed these vectors annihilate the columns of $P$, and the minor on rows $01,02,03,12,23,34$ has determinant $4$ modulo $5$. On the rank-two locus $u,v,w$ cannot all vanish. Otherwise the Pfaffian on indices $0,2,3,4$ would give $4s^2=0$. Since $\eta_{12}=0$, rows $1$ and $2$ of a decomposable form are proportional, with row $2$ equal to $r$ times row $1$ for a unique $r$. This gives
\[
 s=rw,\qquad (1-r)u-v+2rw=0,\qquad u-rv+(2+r)w=0 .
\]
The cross product of the last two coefficient rows is
\[
 (u_r,v_r,w_r)=(2r^2-r-2,\ r^2-2r-2,\ r^2-r+1).
\]
It never vanishes, since $v_r-w_r=2-r$ and $u_2=4$ in $\mathbf F_5$. For each $r$ this is the unique projective solution $[u:v:w]$. The remaining Pfaffian is the one on indices $0,1,3,4$. In these coordinates it is
\[
         u(-v+2w+2rw)+(2u-2v)(v-2w).
\]
On substitution it equals $-b(r)$, where $b(r)=r^5+r^4+r^3+r-2$. These equations also describe the intersection as a scheme. On each of the opens $u\ne0$, $v\ne0$, $w\ne0$, the Plücker equations involving indices $1,2$ give row proportionality with $r$ a regular function. Eliminating row $2$ leaves the displayed four-index Pfaffian. The cross product then gives the inverse morphism on the corresponding open of $b(r)=0$.

In $\mathbf F_5[r]$ one has
\[
                         b=(-r^2+r+2)b'+1 .
\]
The dual linear section therefore consists of five reduced geometric points, all transverse. The original section is transverse in characteristic five by the tangent calculation above, and hence in characteristic zero. Indeed the locus of nontransverse points is closed in the projective Grassmannian section over $\ZZ_{(5)}$, so its image in the base is closed. The linear section in characteristic zero is a smooth surface of degree five. The four linear equations form a regular sequence on the Cohen--Macaulay Plücker ring, giving connectedness of the section and the five restricted Pfaffian generators of its homogeneous ideal. Adjunction gives $-K_Y=\OO_Y(1)$.

For the curve take the binary quadratics given in an affine coordinate by
\[
 (q_0,\ldots,q_5)=(t^2+t+2,\ t^2+t-2,\ t^2-t-2,\ t^2+t+1,\ t^2-3t-2,\ t^2).
\]
Put $f_i=\prod_{j\ne i}q_j$. The $q_i$ are pairwise coprime and $q_5$ is the only one with a multiple root. At infinity all six leading coefficients are one. The $f_i$ thus define a morphism $f:\PP^1\to\PP^5$ with $f^*\OO(1)=\OO(10)$. Away from their zeros, $f$ determines the ratios of the $q_i$. These span the space of binary quadratics, since $q_0-q_1=4$, $q_1-q_2=2t$, and $q_5=t^2$ in the affine coordinate. Thus $f$ is birational and its image has degree ten.

Write $[ij]=x_ix_j$, and introduce the six forms
\[
\begin{aligned}
 R_1&=[12]-2[14]+[24],\qquad R_2=-2[02]+[05]+[25],\\
 R_3&=-4[01]+[03]+3[13],\qquad R_4=-F,\\
 R_5&=-2[12]+3[13]-2[15]-7[23]+6[25]+2[35],\\
 R_6&=-3[13]+4[14]+2[15]-13[34]+4[35]+6[45].
\end{aligned}
\]
To evaluate these forms use $x_i=1/q_i$ on the dense torus. Put $a=q_0$, $b=q_1$, $c=q_2$. The other three quadratics are $(3a+b)/4$, $2c-b$, $(a+c)/2$, respectively, and
\[
                    D=2(b-c)^2-(a-b)(a+c)=0.
\]
For each form multiply by the product of the $q_i$ whose indices occur in it. For $R_1,R_2,R_3$ one obtains $q_4-2q_2+q_1$, $-2q_5+q_2+q_0$, $-4q_3+q_1+3q_0$, all zero. For $R_4,R_5,R_6$ the respective products have index sets $0145$, $1235$, $1345$, and the numerators are $-D$, $3D/4$, $-3D/2$. On expanding the Pfaffians in \eqref{eq:matrix} one finds
\[
\begin{pmatrix}p_0\\p_1\\p_2\\p_3\\p_4\\F\end{pmatrix}
 =
\begin{pmatrix}
0&0&21&-9&0&0\\
21&0&0&-6&0&0\\
0&42&0&-39&0&0\\
0&-84&-21&63&14&-7\\
0&42&7&-18&-7&0\\
0&0&0&-1&0&0
\end{pmatrix}
\begin{pmatrix}R_1\\R_2\\R_3\\R_4\\R_5\\R_6\end{pmatrix}.
\]
The determinant is $2\cdot3^3\cdot7^5$. In a relation among the $R_i$ the coefficients of $[23]$ and $[34]$ force the last two terms to vanish. The other four forms are independent by their coefficients at $[12],[02],[03],[04]$. In particular $F$ is independent of the five Pfaffians. Its zero divisor on $Y$ contains the image of $f$, already of degree ten. It agrees with this image as a scheme since both have degree ten and the Cartier divisor has no embedded points.

At the first five coordinate vertices $f$ has two preimages, the roots of the corresponding $q_i$. At the last vertex it has one preimage, $t=0$, with local coordinates $x_i/x_5=t^2/q_i(t)$ for $i<5$. This branch is ramified. The arithmetic genus is six by adjunction, so these six singularities each have $\delta=1$ and there are no others. On a smooth surface a two-branch singularity of $\delta=1$ is an ordinary node, and a singular one-branch point of $\delta=1$ is an ordinary cusp.
\end{proof}

\begin{lemma}\label{lem:nonzero}
For a general smooth threefold linear section $V$ extending $Y$, the normal derivative of $F$ along $T$ has nonzero class in $H^0(T,\OO_T(1))/W$.
\end{lemma}
\begin{proof}
Write $A_i=A(e_i)$ and extend the matrix to $A(x)+zB$ in one new coordinate. First take $B_{01}=1$ and all other upper entries of $B$ zero. The cusp tangent double point in the chart $x_5=1$ has displacement
\[
                         w=(1,-1,-1,2,-1,0)^t/2
\]
from the coefficients of $t^2/q_i(t)$ at $0$. Put $p(M,N)=p(M+N)-p(M)-p(N)$ and $J(M)=[p(M,A_0)\ \cdots\ p(M,A_5)]$. For a lift of $\partial_z$ with displacement $n_i$ at the vertex $e_i$, differentiation of the Pfaffian equations in the chart $x_i=1$ gives
\[
                 J(A_i)n_i=-p(A_i,B),\qquad (n_i)_i=0 .
\]
Over the tangent double point the first derivative $n'_5$ of this lift must satisfy
\[
          J(A_5)n'_5=-J(A(w))n_5-p(A(w),B),\qquad(n'_5)_5=0 .
\]
In the unsigned convention of \eqref{eq:matrix} one has $p(M,B)=(0,0,M_{34},M_{24},M_{23})^t$. We may take $n_2=n_3=n_5=0$. Substitution in the two systems gives the other lifts as
\[
\begin{aligned}
 28n_0&=-e_2, &182n_1&=21e_0-12e_2+22e_3,\\
 56n_4&=3e_0+6e_1+12e_2, &28n'_5&=3e_0-6e_1-5e_2 .
\end{aligned}
\]
Let $D_F$ be the Hessian of the quadric in \eqref{eq:F}. The reduced values $u_i=e_i^tD_Fn_i$ of the normal derivative are $(0,3/13,0,0,0,0)$. At the cusp the derivative along $w$ is $w^tD_Fn_5+e_5^tD_Fn'_5=0$. The unique linear form with the six values $u_i$ has derivative $\sum_i w_i u_i=-3/26$. Subtraction gives the nonzero class, in the chosen coordinate on the quotient,
\[
                                 0-(-3/26)=3/26 .
\]
The value on $T$ is independent of a change of normal lift since $d(F|_Y)$ vanishes there. Adding $z$ times a linear form to $F$ changes its normal derivative by that form.

Transversality of the Grassmannian section along $Y$ makes the normal-lift equations solvable on $T$ for every $B$. The class just computed is linear in $B$, hence nonzero for general $B$. A general extension $\PP^6$ of $\PP(U)$ cuts a smooth threefold. Indeed three general hyperplanes through $\PP(U)$ cut smoothly off $Y$ by Bertini. Along $Y$ the four hyperplanes defining $\PP(U)$ already have independent conormals. Every such smooth threefold is projectively equivalent to $V_5$. Adding $z$ times a general linear form to $F$ gives a smooth K3 containing $C$ by the extension argument in Section~\ref{sec:cusp}.
\end{proof}

\section{A nonnormal hyperplane section}\label{sec:nonnormal}

\begin{proposition}
There is an integral hyperplane section $Y_0$ of $V_5$ for which the integral rational curves in $|\OO_{Y_0}(2)|$ form a family of dimension at least eleven. On a smooth hyperplane section this dimension is nine.
\end{proposition}
\begin{proof}
Use the hyperplane section described by Kuznetsov, Prokhorov and Shramov \cite[Lemma 5.4.2]{KPS}. Its normalization $\nu:\mathbb F_3\to Y_0$ identifies the minimal section $s$ with a fiber $f_0$, both mapping isomorphically onto the singular line. If $f$ is the fiber class, then $\nu^*H=s+4f$. The pullback class $D=2s+8f$ has
\[
              D^2=20,\qquad -K_{\mathbb F_3}\cdot D=14,\qquad p_a(D)=4 .
\]
With $s=(Y=0)$ in fiber coordinates $[X:Y]$, sections of $\OO(D)$ are of the form
\[
                             A_2X^2+B_5XY+C_8Y^2 .
\]
The coefficients are binary forms on the base of the indicated degrees. Thus $h^0(D)=18$. Put the fiber $f_0$ over $t=0$. Restriction to $s$ fixes the form $A_2$. The corresponding quadratic on $f_0$ has the same value at $s\cap f_0$, and prescribes the two coefficients $B_5(0)=b_0$ and $C_8(0)=c_0$. These are independent linear conditions on the triple. Every descended section satisfies them. Conversely $h^0(Y_0,2H)=23-7=16$ by restriction on $V_5$, so the entire subsystem they define descends.

Choose $A_2$ with two distinct finite roots away from zero. The matched quadratic on $f_0$ has distinct roots, so $b_0^2-4A_2(0)c_0\ne0$. Choose polynomials $R_4,R_2$ of degrees four and two with simple disjoint roots away from zero and the roots of $A_2$. Scale $R_2$ so that $R_4(0)^2R_2(0)=b_0^2-4A_2(0)c_0$. Prescribe $B_5(0)=b_0$ and at each root of $A_2$ prescribe a square root of $R_4^2R_2$. Interpolating $B_5$ with these three values gives a polynomial
\[
                             C_8=\frac{B_5^2-R_4^2R_2}{4A_2}
\]
of degree at most eight with $C_8(0)=c_0$. After homogenizing, the divisor has discriminant $R_4^2R_2$. It contains no fiber, since $B_5$ is nonzero at either root of $A_2$ and the discriminant is nonzero at infinity. It is integral because $R_2$ is nonsquare in $\CC(t)$. Its normalization is the double cover of $\PP^1$ branched at the two roots of $R_2$ and is rational. At a root of $R_4$ its local equation is a square equal to a unit times $(t-a)^2$, an ordinary node. These four nodes account for its arithmetic genus. Its descended Cartier divisor has irreducible support and is generically reduced, since $\nu$ is an isomorphism off the conductor. It is integral because $Y_0$ is Cohen--Macaulay.

The normalization map of this four-nodal curve into $\mathbb F_3$ is an immersion with normal bundle $\OO(12)$. Its nodal image deformations therefore have dimension thirteen and belong to $|D|$, since $\Pic^0(\mathbb F_3)=0$. At the constructed point, intersection with the descended linear system leaves local dimension at least eleven. A general nearby member in this intersection is still integral, four-nodal and has no conductor component. Its descent is integral and rational by the same Cartier divisor argument. Projective pullback is injective, giving the asserted dimension bound on $Y_0$. On a smooth section the normal bundle calculation of Section~\ref{sec:elliptic} gives dimension nine.
\end{proof}

\end{document}